\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsfonts,amssymb,amsthm,booktabs}
\usepackage[letterpaper,textwidth=6in,textheight=9.12in,centering]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=blue,linkcolor=blue,bookmarks=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\lcm}{\operatorname{lcm}}

\def\Z{\mathbb Z}
\def\N{\mathbb N}

\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}

\def\mo{{\rm{mod}\ }}
\def\pmod#1{\ (\mo\ #1)}

\def\lcm{\rm{lcm}}

\def\eq{\equiv}

\def\va{\varphi}

\allowdisplaybreaks[2]

\begin{document}
\hbox{Preprint}
\medskip

\title[Squarefree sums and practical differences]
{Squarefree sums and practical differences of consecutive primes}
\author[Zhi-Wei Sun]{Zhi-Wei Sun}

\address{School of Mathematics, Nanjing
University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}


\begin{abstract}
Let $p_n$ denote the $n$th prime. We show that for any positive integer $m$ there are infinitely many positive integers $n$ such that all the sums $p_{n+i}+p_{n+j}$ are squarefree and all the differences $p_{n+j}-p_{n+i}$ are practical numbers $(0\le i<j\le m)$. Moreover, $p_{n+m}-p_n$ can be bounded solely in terms of $m$. This confirms two conjectures of the author posed in 2014 simultaneously. Our proof uses Maynard's sieve with a squarefree-value restriction and a suitable choice of shifts.
\end{abstract}

\maketitle
\section{Introduction}

A positive integer is said to be squarefree if it is not divisible by the square of any prime. A positive integer $n$ is called practical if every integer in the interval $[1,n]$ is a sum of some distinct (positive) divisors of $n$. Throughout this paper, $\N=\{0,1,\ldots\}$, $\Z^+=\{1,2,\ldots\}$, and $p_n$ denotes the $n$th prime for $n\in\Z^+$.

In June 2014 the author conjectured that for any $m\in\Z^+$ there are infinitely many $n\in\Z^+$ such that all the sums
\[
 p_{n+i}+p_{n+j}\quad(0\le i<j\le m)
\]
are squarefree (see \cite{A244266}). He also conjectured that for any $m\in\Z^+$ there are infinitely many $n\in\Z^+$ such that all the differences
\[
 p_{n+j}-p_{n+i}\quad(0\le i<j\le m)
\]
are practical (see \cite{A244349}).
 In this paper we establish them simultaneously in the following stronger form.

\begin{theorem}\label{main}
For each $m\in\Z^+$, there exists a constant $C_m>0$ such that there are infinitely many $n\in\Z^+$ for which we have
\[
 p_{n+m}-p_n\le C_m
\]
with $p_{n+i}+p_{n+j}$ squarefree and $p_{n+j}-p_{n+i}$ practical for all 
$0\le i<j\le m$.
\end{theorem}

Maynard \cite{Maynard} showed that any sufficiently large admissible set of shifts has infinitely many translates containing at least $m+1$ primes. To use his method here, we choose shifts whose positive differences are practical and which contain no three-term arithmetic progression. We prescribe congruences both to make the primes in the translate consecutive and to exclude small square divisors of the pairwise sums. We then show that the remaining square divisors can be excluded without exhausting the surplus in Maynard's weighted prime count.

\section{Preliminaries}

\begin{lemma}\label{practical}
Let $L\in\N$ and $b\in\Z^+$ with $b\le 2^L$. Then $2^Lb$ is practical.
\end{lemma}

\begin{proof}
Write $2^Lb=2^ec$ with $e\ge L$ and $c$ odd. Thus $c\le 2^e$. If $c=1$, the assertion follows from binary expansions. Suppose that $c>1$. For any integer $0\le t\le 2^ec$, write $t=qc+r$ with $0\le r<c$ and $0\le q\le 2^e$. The binary expansions of $q$ and $r$ express each as a sum of distinct members of $\{2^j:0\le j\le e\}$. Consequently $t$ is a sum of distinct members of
\[
 \{2^j:0\le j\le e\}\ \cup\ \{c2^j:0\le j\le e\}.
\]
The two sets are disjoint since $c>1$ is odd, and all their members divide $2^ec$. This proves the lemma.
\end{proof}

Recall that a set $\mathcal H=\{h_1,\ldots,h_k\}$ of distinct nonnegative integers is admissible if for every prime $p$ there is a residue class modulo $p$ not occupied by any of its members. Write $\mathcal P$ for the set of primes, $\mathbf 1_{\mathcal P}$ for its indicator function, and $\va$ for Euler's totient function. In the sequel $X$ is a parameter tending to infinity. We use the following consequence of Maynard's sieve.

\begin{lemma}\label{Maynard}
Let $m\in\Z^+$. For a sufficiently large integer $k$ depending only on $m$, the following holds for any fixed admissible set $\mathcal H=\{h_1,\ldots,h_k\}$. Put
\[
 z=\log\log\log X,\qquad W=\prod_{\substack{p\le z\\p\in\mathcal P}}p,\qquad R=X^{1/5}.
\]
For any integer $v$ with $\gcd(v+h_s,W)=1$ $(1\le s\le k)$, set
\[
 \mathcal I=\{u\in\Z:X\le u<2X,\ u\eq v\pmod W\}.
\]
Then there exist real coefficients $\lambda_{\mathbf d}$, indexed by $\mathbf d=(d_1,\ldots,d_k)\in(\Z^+)^k$ and supported on $\prod_s d_s\le R$ with $\gcd(\prod_s d_s,W)=1$, such that, with
\begin{equation}\label{weights}
 w(u)=\left(\sum_{\substack{d_s\mid u+h_s\\1\le s\le k}}\lambda_{\mathbf d}\right)^2\ \ \t{and}\ \ T=\sum_{u\in\mathcal I}w(u),
\end{equation}
we have, for all sufficiently large $X$,
\begin{equation}\label{surplus}
 T\asymp\frac{\va(W)^kX(\log R)^k}{W^{k+1}}\ \ \t{and}\ \ 
 \sum_{u\in\mathcal I}w(u)\sum_{s=1}^k\mathbf 1_{\mathcal P}(u+h_s)>(m+1)T.
\end{equation}
Moreover, for some fixed constant $c>0$, we have
\begin{equation}\label{lambda}
 \max_{\mathbf d}|\lambda_{\mathbf d}|\ll(\log X)^c.
\end{equation}
Here the estimates are uniform in the choice of $v$ subject to the stated coprimality conditions.
\end{lemma}

\begin{proof}
By the Bombieri--Vinogradov theorem, we may use a level of distribution $\theta<1/2$ with $\theta>2/5$ in \cite[Proposition 4.1]{Maynard}, taking its parameter $\delta=\theta/2-1/5$. By \cite[Proposition 4.3]{Maynard}, the supremum $M_k$ of the ratio $\sum_s J_k^{(s)}(F)/I_k(F)$ in his variational problem tends to infinity as $k\to\infty$. Hence for sufficiently large $k$ we can choose a fixed smooth sieve function $F$ supported on the simplex
\[
 \mathcal R_k=\{(t_1,\ldots,t_k)\in[0,1]^k:t_1+\cdots+t_k\le1\}
\]
with $I_k(F)>0$, all $J_k^{(s)}(F)>0$, and
\[
 \frac{1}{5}\frac{\sum_{s=1}^k J_k^{(s)}(F)}{I_k(F)}>m+1.
\]
Here $I_k(F)$ is the integral of $F^2$ over $[0,1]^k$ and $J_k^{(s)}(F)$ is the integral over the other $k-1$ variables of the square of the integral of $F$ with respect to $t_s$. Such smooth functions may be used by the approximation argument in \cite[proof of Proposition 4.2]{Maynard}.

Take the coefficients from \cite[Proposition 4.1]{Maynard}. Its two asymptotic formulas give \eqref{surplus}, since the ratio of the weighted prime count to $T$ tends to $(1/5)\sum_s J_k^{(s)}(F)/I_k(F)$. These coefficients have the required support, and \eqref{lambda} follows, in fact with $c=k$, from \cite[(5.9)]{Maynard} since $F$ is fixed and bounded. For the asserted uniformity, once $X$ is sufficiently large all prime divisors of the nonzero differences $h_i-h_j$ divide $W$. The main terms in Maynard's expansion of the two sums are then independent of the particular allowed residue $v$. The errors in the first are bounded by the errors in counting residue classes of integers, and those in the second by the maximal prime-distribution errors over reduced residue classes (see \cite[(5.1)--(5.3) and (5.15)--(5.20)]{Maynard}). The asymptotic formulas therefore hold uniformly for such $v$.
\end{proof}

\section{Choice of shifts and congruences}\label{sec:shifts}

Fix $m\in\Z^+$ and choose $k$ as in Lemma~\ref{Maynard}, with $k>m+1$. Put
\[
 K=\binom{k}{2},\ \ B=k+K,\ \ D=2^LB!,
\]
where $L\ge2$ is an integer chosen so that $2^L\ge B!2^k$. Set
\begin{equation}\label{shifts}
 h_s=D2^s\quad(1\le s\le k)\ \ \t{and}\ \ \mathcal H=\{h_1,\ldots,h_k\}.
\end{equation}
For any $1\le i<j\le k$ the positive difference $h_j-h_i$ is practical by Lemma~\ref{practical}, since
\[
 h_j-h_i=2^L B!(2^j-2^i),\qquad 1\le B!(2^j-2^i)\le 2^L.
\]
If $p\le B$ is prime, every $h_s$ is zero modulo $p$. For $p>B$ there are at most $k<p$ residue classes represented by the $h_s$. Thus $\mathcal H$ is admissible. Also
\begin{equation}\label{noAP}
 2h_s-h_i-h_j\ne0\quad(1\le i<j\le k,\ 1\le s\le k),
\end{equation}
since a sum of two distinct powers of two is not a power of two.

Let $\mathcal A$ be the set of integers $r$ with $h_1<r<h_k$ and $r\notin\mathcal H$. For each $r\in\mathcal A$ choose a prime $\ell_r>2h_k+B$, with all these primes distinct and with
\begin{equation}\label{smallloss}
 K\sum_{r\in\mathcal A}\frac1{\ell_r}<\frac1{4k}.
\end{equation}
This is possible since $\mathcal A$ is finite and there are arbitrarily large primes. All the choices in this section depend only on $m$ and not on $X$.

Take $X$ so large that $z$ in Lemma~\ref{Maynard} exceeds $B$, all the $\ell_r$ and all the absolute values in \eqref{noAP}. We choose $v\bmod W$ via the Chinese remainder theorem as follows:
\begin{itemize}
 \item For $p\le B$, take $v\eq1\pmod p$.
 \item For $p=\ell_r$ with $r\in\mathcal A$, take $v\eq-r\pmod p$.
 \item For each other prime $p\mid W$, avoid the residue classes given by
 \[
 v+h_s\eq0\pmod p\quad(1\le s\le k)\ \ \t{and}\ \ 
 2v+h_i+h_j\eq0\pmod p\quad(1\le i<j\le k).
 \]
\end{itemize}
The last choice is possible since $p>B$ is odd and there are at most $B$ excluded classes. For $p=\ell_r$, we have $p\nmid h_s-r$ as $r\notin\mathcal H$ and $|h_s-r|<p$. Consequently $\gcd(v+h_s,W)=1$ for every $s$, and Lemma~\ref{Maynard} applies.

For any $u\in\mathcal I$ and $r\in\mathcal A$, the integer $u+r$ is divisible by $\ell_r$. It is composite for sufficiently large $X$. Thus all primes in $[u+h_1,u+h_k]$ belong to $u+\mathcal H$. For $i<j$ put
\begin{equation}\label{linear}
 L_{ij}(u)=2u+h_i+h_j.
\end{equation}
Since $u$ is odd and $4\mid D$, we have $L_{ij}(u)\eq2\pmod4$. Further, for every odd prime $p\mid W$ other than the $\ell_r$, the choice of $v$ gives $p\nmid L_{ij}(u)$. Indeed for $p\le B$ the value is congruent to $2$ modulo $p$, and for the remaining such primes the last congruence condition applies.

\section{Exclusion of square divisors}

We keep $m,k,\mathcal H$ fixed and use the weights \eqref{weights}, with all estimates below taken as $X\to\infty$. Implicit constants may depend on the fixed choices. Set
\[
 E=\left(\sum_{\mathbf d}|\lambda_{\mathbf d}|\right)^2.
\]
Let $\tau_k(d)$ be the number of ordered factorizations of $d$ into $k$ positive integers. We have
\[
 \sum_{d\le R}\tau_k(d)
 \le R\left(\sum_{j\le R}\frac1j\right)^{k-1}
 \ll R(\log R)^{k-1},
\]
by summing over the first $k-1$ factors and bounding the number of possible last factors. Since the number of supported tuples is at most $\sum_{d\le R}\tau_k(d)$, it follows from \eqref{lambda} that
\begin{equation}\label{Ebound}
 E\ll R^2(\log X)^{O(1)}.
\end{equation}
Also, $W\ll(\log\log X)^2$ (as in \cite[Section 4]{Maynard}), so the first estimate in \eqref{surplus} gives $T\gg X/(\log X)^{O(1)}$. In particular, as $R=X^{1/5}$,
\begin{equation}\label{allbounds}
 \frac{\sqrt X E}{T}\ll X^{-1/10}(\log X)^{O(1)}=o(1).
\end{equation}
In particular, an error of order $E$ for each possible prime square divisor will be negligible in total.

\subsection{Comparing weights of residue classes}
Let $M$ be any positive multiple of $W$. Call a class $a\bmod M$ allowed if $a\eq v\pmod W$ and $\gcd(a+h_s,M)=1$ for all $s$. For any two allowed classes $a,a'\bmod M$ we claim that
\begin{equation}\label{equidist}
 \sum_{\substack{X\le u<2X\\u\eq a\pmod M}}w(u)
 =\sum_{\substack{X\le u<2X\\u\eq a'\pmod M}}w(u)+O(E),
\end{equation}
where $u$ runs over integers, and the constant is absolute. To see this, expand $w(u)$ as a sum over pairs of tuples $\mathbf d,\mathbf e$. In either residue class all terms with $\gcd(\prod_s d_se_s,M)>1$ vanish. For any remaining pair, the congruences
\[
 u\eq-h_s\pmod{\lcm(d_s,e_s)}\quad(1\le s\le k)
\]
are either incompatible, or they give one residue class modulo $Q=\lcm(d_1,e_1,\ldots,d_k,e_k)$. In the latter case $\gcd(M,Q)=1$, so the count of integers in $[X,2X)$ satisfying these congruences together with $u\eq a\pmod M$ is $X/(MQ)+O(1)$, independently of $a$. The same holds for $a'$. Summing the absolute errors times $|\lambda_{\mathbf d}\lambda_{\mathbf e}|$ proves \eqref{equidist}. In particular, if there are $b\ge1$ allowed residue classes modulo $M$, the weight of any one of them is at most
\begin{equation}\label{avg}
 \frac{T}{b}+O(E).
\end{equation}
Indeed these classes are disjoint subsets of $\mathcal I$, and $w(u)\ge0$.

\subsection{Square divisors of a given sum}
Fix $1\le i<j\le k$. We bound the weight of those $u\in\mathcal I$ for which $q^2\mid L_{ij}(u)$ for some prime $q$. We have already excluded $q=2$ and all other primes dividing $W$ except the $\ell_r$.

\smallskip\noindent\textit{Case 1. $q=\ell_r$ for some $r\in\mathcal A$.}
Take $M=Wq$. Since $W$ is squarefree, precisely $q$ classes modulo $M$ lift $v\bmod W$, and all are allowed. They represent exactly the $q$ classes modulo $q^2$ lying over $v\bmod q$. As $q$ is odd, at most one satisfies $2u+h_i+h_j\eq0\pmod{q^2}$. By \eqref{avg}, the weight of the integers with $q^2\mid L_{ij}(u)$ is at most
\begin{equation}\label{exception}
 \frac Tq+O(E).
\end{equation}

\smallskip\noindent\textit{Case 2. $q>z$.}
Since $0<L_{ij}(u)<5X$ for $u\in\mathcal I$ and sufficiently large $X$, we need only consider $q<\sqrt{5X}$. Take $M=Wq^2$. As $q\nmid W$, the classes modulo $M$ above $v\bmod W$ correspond bijectively to the $q^2$ classes modulo $q^2$. At most $k$ classes modulo $q$ are excluded by the coprimality conditions, so at least $q(q-k)$ classes modulo $M$ are allowed. The unique class modulo $q^2$ in which $q^2\mid L_{ij}(u)$ gives an allowed class modulo $M$: otherwise $u\eq-h_s\pmod q$ for some $s$, implying that $q\mid 2h_s-h_i-h_j$, which is impossible by \eqref{noAP} and our choice of $z$. Hence \eqref{avg} gives
\[
 \sum_{\substack{u\in\mathcal I\\q^2\mid L_{ij}(u)}}w(u)
 \le\frac{T}{q(q-k)}+O(E).
\]
For all sufficiently large $X$ we have $z>2k$. Summing over primes $z<q<\sqrt{5X}$ thus gives
\begin{equation}\label{large}
 \sum_{\substack{q\in\mathcal P\\z<q<\sqrt{5X}}}
 \sum_{\substack{u\in\mathcal I\\q^2\mid L_{ij}(u)}}w(u)
 \ll T/z+\sqrt X E=o(T),
\end{equation}
where the last step follows from \eqref{allbounds} and $z\to\infty$.

\subsection{Completion of the proof}
Let $\mathcal B$ be the set of all $u\in\mathcal I$ such that $L_{ij}(u)$ is not squarefree for at least one pair $1\le i<j\le k$. By \eqref{exception}--\eqref{large} and the finiteness of $\mathcal A$, we have
\[
 \sum_{u\in\mathcal B}w(u)\le KT\sum_{r\in\mathcal A}\frac1{\ell_r}+o(T)<\frac{T}{2k}
\]
for all sufficiently large $X$, by \eqref{smallloss}. In particular, removing $\mathcal B$ decreases the weighted prime count by less than $T/2$. It follows from \eqref{surplus} that
\begin{align*}
 \sum_{u\in\mathcal I\setminus\mathcal B}w(u)
 \sum_{s=1}^k\mathbf 1_{\mathcal P}(u+h_s)
 >(m+1)T-\frac T2>m\sum_{u\in\mathcal I\setminus\mathcal B}w(u).
\end{align*}
By nonnegativity, some $u\in\mathcal I\setminus\mathcal B$ has at least $m+1$ primes among the integers $u+h_s$ $(1\le s\le k)$.

By the construction in Section~\ref{sec:shifts}, there are no primes in $[u+h_1,u+h_k]$ outside this translate of $\mathcal H$. Thus the first $m+1$ primes in this interval form a block $p_n,p_{n+1},\ldots,p_{n+m}$ of consecutive primes. All their pairwise sums are squarefree since $u\notin\mathcal B$, and all their positive pairwise differences are practical by \eqref{shifts} and Lemma~\ref{practical}. Finally,
\[
 p_{n+m}-p_n\le h_k-h_1=D(2^k-2),
\]
which depends only on $m$. As $X$ can be taken arbitrarily large, the first prime of the block is unbounded. This proves Theorem~\ref{main}.\hfill$\square$

\medskip
\noindent{\bf AI disclosure.} We use AI in the preparation and checking of this manuscript.


\begin{thebibliography}{99}
\bibitem{Maynard} J. Maynard, \emph{Small gaps between primes},
Ann. of Math. (2) \textbf{181} (2015), 383--413.
\href{https://arxiv.org/abs/1311.4600}{arXiv:1311.4600}.

\bibitem{A244266} Z.-W. Sun, Sequence A244266 (2014), in
The On-Line Encyclopedia of Integer Sequences,
\url{https://oeis.org/A244266}.

\bibitem{A244349} Z.-W. Sun, Sequence A244349 (2014), in
The On-Line Encyclopedia of Integer Sequences,
\url{https://oeis.org/A244349}.
\end{thebibliography}
\end{document}